\documentclass[11pt,a4paper]{article}
\usepackage[margin=29mm,headheight=14pt]{geometry}
\usepackage{amsmath,amsthm,amssymb}
\usepackage[hidelinks]{hyperref}
\usepackage{url}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}

\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\companion}{\href{https://github.com/JYuhao88/inverse-scattering/tree/715157c3d6ad851c06c4dd388f4e54bd684c4ad2/companions/directions-and-sources}{the companion code (commit \texttt{715157c})}}
\author{Yuhao Jiang\\[2pt]\small Independent Researcher\\[-1pt]\small\texttt{jyh764790374@gmail.com}}
\date{\small Preprint v1.0 \enspace\textperiodcentered\enspace 1 January 2027}
\hypersetup{pdfauthor={Yuhao Jiang},pdftitle={Exceptional directions for a single incident wave with a variable sound-soft competitor},pdfsubject={Research preprint, version 1.0}}
\title{Exceptional directions for a single incident wave\\ with a variable sound-soft competitor}
\newcommand{\Sph}{\mathbb S^2}
\newcommand{\hd}{\dim_{\mathrm H}}
\newcommand{\cD}{\mathcal D}

\newcommand{\cV}{\mathcal V}

\newcommand{\cQ}{\mathcal Q}

\begin{document}
\maketitle
\begin{abstract}
Fix a bounded connected smooth sound-soft obstacle in three dimensions
with connected exterior, and fix a positive wavenumber. We consider the
directions of incidence for which some other obstacle of the same class
has the same full complex far field. The competing obstacle may be chosen
separately at each direction. We prove that this exceptional set has
Hausdorff dimension at most one. The argument uses common hypersurface
factors of the outgoing and conjugate fields on complex lines of incident
directions. A trace over the common factors rules out moving zero surfaces.
To treat competitors contained in the reference obstacle we propagate
solutions to common open sets and separate the remaining candidates in
volume. The assertion allows exceptional single directions.
\end{abstract}

\section{Statement and distinctions}
Let $\cD$ be the class of bounded, nonempty, connected open sets $D$ in
$\R^3$ with $C^\infty$ boundary and connected exterior
$X_D=\R^3\setminus\overline D$. Fix $k>0$. For $d\in\Sph$ write
\[
 U_D(x,d)=e^{\ii k d\cdot x}+u_D^s(x,d),\qquad
 (\Delta+k^2)U_D=0\ \text{in }X_D,\qquad U_D|_{\partial D}=0.
\]
The scattered field $u_D^s$ is outgoing in the Sommerfeld sense.
Write $F_D(\omega,d)$ for the coefficient of $e^{\ii k|x|}/|x|$ at
infinity, where $\omega=x/|x|$. All equalities of far fields below
include the complex phase and hold for every observation direction.

\begin{theorem}\label{t:main}
For each $O\in\cD$ and $k>0$ the set
\[
 B(O,k)=\big\{d\in\Sph:\ \exists D\in\cD,\ D\ne O,\
                F_D(\cdot,d)=F_O(\cdot,d)\big\}
\]
has Hausdorff dimension at most one. No common size, curvature or
topological bound is imposed on the competitors.
\end{theorem}

For a fixed pair, the classical spectral argument of Schiffer
(see \cite{CK}) gives only finitely many incident directions of equality.
Liu \cite[Theorem 2.1]{Liu} gives a probabilistic formulation for a
preassigned pair. An uncountable union of finite sets may cover the sphere.
The issue here is to take the union over the second obstacle \emph{before}
discarding directions. The null set is allowed to depend on $O$.
If even one exceptional pair exists, simultaneous rotation of the
obstacles and the incident direction produces a pair at every direction.
Thus the theorem does not settle uniqueness for a prescribed single wave
over all pairs.

There are two other distinctions. Diao and Lu \cite{DL} obtain
simultaneous discrimination of a finite-dimensional radial class using
random pairs of illumination and observation directions. Here the data
are a complete angular pattern for one illumination, and the reference
obstacle is fixed. Prescribed-wave examples outside our shape class
include the separated common reflector of Wu and Yang \cite{WY}
and the piecewise smooth Dirichlet examples with reentrant corners in
Diao, Liu and Tao \cite[Theorem 1.4 and Remark 1.3]{DLT}. The hypotheses
on connectivity and boundary smoothness in Theorem~\ref{t:main} should
therefore be kept in view when comparing the statements.

The exterior Dirichlet problem, Rellich's lemma, unique continuation,
Green's representation and mixed reciprocity are used in their usual
forms \cite{CK}. We use local factorization of holomorphic germs,
Weierstrass preparation and the basic theory of analytic hypersurfaces
\cite{Chirka}. Section~\ref{s:traces} gives the trace argument explicitly
because common zeros may escape to infinity in the complex parameter.
Sections~\ref{s:graphs} and \ref{s:extend} treat the two roles of
analyticity separately. The last section handles possible contact and
the varying geometry.

\section{Traces over common hypersurfaces}\label{s:traces}
For holomorphic functions $F,G$, neither identically zero on the
connected domain in question, let $D$ denote their common divisor.
Locally it consists of common irreducible factors of codimension one,
each counted with the lesser multiplicity. This prescription is
independent of local defining units. It omits lower-dimensional
coincidences. On a product $P\times\C$ use $z$ for the last coordinate.
If $F(x,0)\ne0$ for $x\in P$, then the fibre $D_x$ is locally finite in
$z$, counted with the orders of the restrictions of local defining
functions. No such restriction is identically zero.

The next statement is a special case of Ueda's reciprocal power
sum lemma \cite[Lemma~3]{Ueda}. The locally uniform tail bound below
gives his condition $(C_m)$. We include a cutoff proof to make the
role of multiplicities explicit.

\begin{lemma}[Reciprocal traces]\label{l:trace}
Let $P$ be a complex domain and $D$ an effective divisor on $P\times\C$
contained, including multiplicities, in the zero divisor of $F$. Assume
$F(x,0)\ne0$ and, locally uniformly in $x$,
\[
        |F(x,z)|\le C\exp(C(1+|z|)^\rho)
\]
for a fixed $\rho>0$. For every integer $m>\rho$,
$T_m(x)=\sum_{z\in D_x} z^{-m}$ is holomorphic.
\end{lemma}
\begin{proof}
On compact base sets a disc about zero is free of roots. Jensen's formula
at zero with radius $2R$ bounds the number of fibre points in $|z|\le R$
by $O(R^\rho)$ for $R\ge1$. The tail beyond $R$ is $O(R^{\rho-m})$ by
dyadic summation. Choose a smooth cutoff $\chi$ equal to one on the
unit disc and zero off the disc of radius two. The sum with summands
$\chi(z/R)z^{-m}$ is continuous by local Weierstrass preparation and
continuity of polynomial roots with multiplicity. Indeed finitely many
small circles isolate all relevant roots over each fixed base point and
the compact remainder stays free of roots nearby.

Restrict to a coordinate disc in the base, with coordinate $s$ and a
slightly larger concentric disc compactly contained in the domain.
Restrictions of local divisor equations still define the fibre lists,
as they divide the restriction of $F$ and $F(s,0)\ne0$.
On a closed subdisc, away from finitely many branch values for fixed $R$,
the entries in $|z|\le2R$ are locally holomorphic branches $z_j(s)$
with multiplicity. To see this, use Weierstrass polynomials on finitely
many smaller cylinders covering the relevant compact piece, and the
discriminants of their reduced polynomials. Identically coincident
branches retain their weights.

Writing $\dd A$ for area measure, we claim on the smaller disc $P_0$ that
\begin{equation}\label{e:area}
  \int_{P_0}\sum_{|z_j|\le2R}|z_j'(s)|^2\dd A(s)=O(R^{\rho+2}).
\end{equation}
Constant branches contribute zero. By the area formula on the
nonconstant branches the left side is bounded by the integral over
$|z|\le2R$ of the number of zeros of $F(\cdot,z)$ in $P_0$, with
multiplicity. One can partition the regular, noncritical part into
countably many injective pieces to apply the formula. At each such
preimage the order of $F$ is at least the branch weight. With $s_0$
the centre, Jensen on the larger disc bounds the count for almost every
$z$ by $C_1(C_2 R^\rho-\log|F(s_0,z)|)$. The exceptional zeros of
$F(s_0,\cdot)$ form a discrete set. The area mean of the logarithm on
$|z|\le2R$ is at least $\log|F(s_0,0)|$. This proves \eqref{e:area}.

By Cauchy--Schwarz and the fibre count the integral of
$\sum_{|z_j|\le2R}|z_j'|$ is $O(R^{\rho+1})$. Only the cutoff contributes
to the antiholomorphic derivative of the sum. Its contribution per entry
is at most $C R^{-m-1}|z_j'|$ on the annulus. The resulting $L^1$ bound
is $O(R^{\rho-m})$. The derivative is also the distributional derivative,
since boundary integrals around the finitely many excluded points vanish
upon shrinking the circles for fixed $R$. The locally uniform limit is
therefore holomorphic on each coordinate disc. Continuity and iterated
Cauchy integration give joint holomorphy.
\end{proof}

\begin{lemma}[Rotating sector]\label{l:sector}
For $a\in\C\setminus\{0\}$ suppose $A_\pm(w,t)$ are holomorphic for
$|w|<r$, $t\in\C$, with $|A_\pm|\le C\exp(C|t|)$ there. The functions
\[
       F_\pm(w,t)=\exp(\pm at/w)+w A_\pm(w,t)
\]
have no common hypersurface germ over $0<|w|<\delta$, for some
$\delta>0$. The choice is uniform for fixed $r,C$ and a fixed
positive lower bound on $|a|$.
\end{lemma}
\begin{proof}
Shrink the disc so $|F_+(w,0)|\ge1/2$. At a common zero,
\[
 e^{|\Re(at/w)|}\le C|w|e^{C|t|},\qquad
 |t|\ge L(w)=C^{-1}\log(1/(C|w|))>1 .
\]
Consequently $|\Re(at/w)|\le |at/w|/2$ after another shrinking.
For $z=x+\ii y=at/w$ this implies
$\Re(-z^{-2})=(y^2-x^2)/|z|^4\ge 1/(2|z|^2)$.
Let $D$ be the common divisor. Lemma~\ref{l:trace} with $\rho=1$
on the punctured disc gives a holomorphic function
\[
             H(w)=\sum_{t\in D_w} -\left(\frac{w}{at}\right)^2 .
\]
Jensen applied to $F_+(w,\cdot)$ bounds the count through $R\ge1$
by $C_a R/|w|$. Dyadic summation from $L(w)$ gives
$|H(w)|\le C'_a |w|/L(w)$. Hence $H$ extends by zero at zero.
Its real part is nonnegative and has an interior minimum. The strict
sign of every summand now forces every fibre to be empty.
\end{proof}

\begin{remark}
Isolated coincidences really occur. For $A_+=A_-=-t$ take
$w_j^2=a(-1)^j/(\ii\pi j)$ and $t_j=(-1)^j/w_j$ for $j\ge1$.
Both equations hold. Their product condition gives $(wt)^2=1$,
and along each resulting branch the exponential equation has isolated
solutions. Counting all coincident zeros in $H$ would give spurious
positive values.
\end{remark}

\begin{lemma}[Propagation of absence of moving factors]\label{l:prop}
Let $P$ be a connected domain in $\C^p$. Suppose $F,G$ are holomorphic
on $P\times\C$, and $F$ has finite order in the last variable on
each compact base set, with order allowed to depend on that set.
Assume the common divisor misses every fibre above an open real box in
$P\cap\R^p$. Then each local common hypersurface component is a cylinder
over a spatial hypersurface, independent of the last variable.
\end{lemma}
\begin{proof}
If a component lies over points where $F(x,\cdot)$ vanishes identically,
it lies in $\{F(x,b)=0\}\times\C$ for any fixed $b$ for which
$F(\cdot,b)$ is nontrivial. Local factorization gives the assertion for it.
Otherwise choose a point $(x_1,t_1)$ on the component with
$F(x_1,b)\ne0$ for some $b$. The complement of $\{F(\cdot,b)=0\}$ is
path connected, as can be seen by detours in complex lines in small balls.
It contains a smaller real box of the kind in the hypothesis. Take a
connected relatively compact neighbourhood of a path from this box to
$x_1$ inside that complement. On its closure one finite order suffices.
For all integers $m$ above this order, Lemma~\ref{l:trace} applied with
$z=t-b$ gives holomorphic traces. They vanish on a real subbox and hence
everywhere on the neighbourhood.

At $x_1$ choose one such integer $M$. The meromorphic function
\[
              \sum_{z\in D_{x_1}} \frac{z^{-M}}{1-\lambda/z}
\]
uses the shifted fibre coordinates. The series converges normally
off its discrete poles by the same tail bound. Its Taylor coefficients
at zero all vanish, but the entry $t_1-b$ gives a pole which cannot
cancel, since repeated entries have positive multiplicity. This
contradiction proves the lemma.
\end{proof}

\section{Rigidity of a moving zero graph}\label{s:graphs}
Put $\cQ=\{d\in\C^3:d\cdot d=1\}$, using the complex bilinear product.
The exterior solution of $O$ extends holomorphically in $d\in\cQ$
by applying the continuous exterior Dirichlet solution operator to
the incident trace. On real compact subsets of $X_O$ this family is
locally bounded, as are its spatial derivatives. A \emph{continued
family} on a connected open $X\subset\R^3$ containing the far region
will mean a Helmholtz solution $\cV(x,d)$ for all $d\in\cQ$, holomorphic
in $d$, bounded on compact products, and equal to $U_O$ in the far
region. Its existence in an extension beyond $X_O$ will be proved only
under the hypothesis of Lemma~\ref{l:domain}.

\begin{lemma}\label{l:finite}
For any continued family and any complex line $d(t)=d_0+t\zeta$ in
$\cQ$, $\zeta\ne0$, the two fields
\[
 V_+(x,t)=\cV(x,d(t)),\qquad
 V_-(x,t)=\overline{\cV(x,\overline{d(t)})}\quad (x\text{ real})
\]
extend jointly holomorphically to a common connected complex
neighbourhood of $X$ times $\C$. They have only cylindrical common
hypersurface components there, independent of $t$.
\end{lemma}
\begin{proof}
We supply the growth details needed to apply Lemma~\ref{l:prop}.
On a real ball where a Helmholtz solution is defined, it extends to
a complex ball at the same centre with radius a fixed fraction of the
real radius and bound by a constant times its real supremum.
Indeed multiply by a smooth cutoff equal to one on the inner half ball
and represent by the free fundamental solution. Derivatives of the
solution in the commutator are integrated by parts onto the kernel and
cutoff. The kernel $e^{\ii k\sqrt{(x-y)^2}}/(4\pi\sqrt{(x-y)^2})$
has an analytic branch near the centre uniformly for $y$ in the
cutoff annulus. The fraction can be taken independent of $t$, since
$k$ is fixed. Smaller complex balls with real centres glue on
intersections by uniqueness on their real parts. This proves joint
holomorphy, including for $V_-$ by first conjugating at real $x$.

Fix a closed ball strictly outside a fixed sphere enclosing $O$.
On the ball the incident fields are bounded by $C\exp(C|t|)$.
The same bound holds for the scattered Cauchy data on the sphere
by exterior well-posedness, and thus for the scattered fields on the
ball by Green's representation. The local complex extension above
preserves the bound on a smaller starting ball. Write $V_\pm=
\sum_{j\ge0}v_j(x)t^j$. Cauchy's estimate on circles of radius $j$
there gives $|v_j|\le C^{j+1}/j!$. On any compact complex base set
the unit circle instead gives $|v_j|\le C_K$. Propagate the first
bound along finite overlapping complex ball chains by the three-circles
inequality on lines through ball centres. At each step choose concentric
balls with the smallest in the previously controlled region, the largest
compactly contained and the intermediate one covering the next centre.
The exponent of the factorial is multiplied by a strictly positive
interpolation weight at each step. A finite cover gives on each compact
set $|v_j|\le C_K^{j+1}/(j!)^{\eta_K}$ for some $\eta_K>0$.
Summation, splitting at a large multiple of $(1+|t|)^{1/\eta_K}$,
gives the required finite order.

It remains to find a real open set above which the divisor is absent.
For a real unit vector $n$ put $x=n/w$, initially $w>0$ small.
In the sphere representation the distance to a source point $y$ is
\[
 w^{-1}\sqrt{1-2w n\cdot y+w^2|y|^2}.
\]
The root equals one at zero. Subtracting $1/w$ leaves an analytic
bounded function there. The incoming representation for the conjugate
field uses the opposite sign of $\ii k$. Factoring out
$e^{\pm\ii k/w}$ from the kernels and their $y$-normal derivatives
leaves $w$ times bounded analytic functions. Thus for either sign
\[
 e^{\mp\ii k/w}V_\pm(n/w,t)
 =e^{\pm\ii k(d(t)\cdot n-1)/w}+w A_\pm(w,t),
 \qquad |A_\pm(w,t)|\le C e^{C|t|}.
\]
The right sides extend to the entire small punctured complex $w$-disc.
This formula continues the real-radius germ, with no conjugation of $w$.

On a real cap choose $|\zeta\cdot n|$ bounded below by a positive
constant. Shift $t$ by the bounded value for which $d(t)\cdot n=1$.
Lemma~\ref{l:sector} applies uniformly with $a=\ii k\zeta\cdot n$.
A common factor through a real far point would restrict to a common
nonunit on its radial slice. It cannot vanish identically on the slice,
since the first normalized field is nonzero at the shifted origin
and is entire in $t$. This proves absence over a real far box.
Lemma~\ref{l:prop} completes the proof.
\end{proof}

\begin{proposition}\label{p:graphs}
For a continued family on $X$, outside a set of real directions of
Hausdorff dimension at most one, every smooth two-dimensional patch in
$X$ on which $\cV(\cdot,d)$ vanishes consists of zeros for \emph{all}
directions.
\end{proposition}
\begin{proof}
First consider a real analytic zero graph $x_3=g(d,y)$, $y=(x_1,x_2)$,
on a product of a real direction patch and an open rectangle. Complexify
it in local coordinates compatible with conjugation. Both the field
and its reflected conjugate vanish on the complexified graph by the
identity theorem. At any real $d_0$ choose a real orthonormal tangent
basis $e_1,e_2$. The lines $d_0+t(e_1\pm\ii e_2)$ lie in $\cQ$.
On each line the graph gives a common hypersurface by division by its
monic linear equation in $x_3$. Lemma~\ref{l:finite} makes it constant
in $t$. The two directions span the complex tangent plane, so the graph
is independent of $d$. Connectedness of $\cQ$ and the identity theorem
now give vanishing for every direction.

For the reduction to such graphs use countably many coordinate boxes
in real direction and space, permitting permutations of spatial axes.
Choose boxes where one real component has strictly one-signed
$x_3$ derivative and opposite signs on the two end faces. On a smaller
product this determines a unique real analytic zero graph. Evaluate
the other component on the graph. If it is nontrivial on the product,
choose one interior $y$ for which it is nontrivial in $d$. All directions
for which it vanishes on an open part of the graph must belong to the
zero set of this nontrivial real analytic function of $d$, by analyticity
in $y$. This set has dimension at most one. Indeed at any zero of finite
order some derivative of one order less vanishes with nonzero gradient,
and the resulting regular curves admit countable covers. If the other
component is identically zero on the product, the preceding paragraph
applies.

These boxes cover all regular points of smooth zero patches, since a
nonzero component gradient determines a graph containing that patch
locally. Regular points are dense in each patch. Vanishing of the field
and its gradient on a relatively open piece would give zero Cauchy
data and hence the zero solution, contrary to the incident field.
Continuity deals with the remaining points.
\end{proof}

In $X_O$ itself there are no common zeros for all directions.
For $x\in X_O$ the outgoing Dirichlet Green function with pole $x$
has far field $U_O(x,-\omega)/(4\pi)$ by mixed reciprocity.
Vanishing would contradict its pole by Rellich uniqueness and continuation
in $X_O\setminus\{x\}$. This assertion is deliberately restricted to
the physical exterior.

\section{Simultaneous continuation from a large set}\label{s:extend}
We give the real-variable input explicitly to keep track of arbitrary,
possibly nonmeasurable, sets of directions.

For comparison, Xie \cite[Theorem~2.1]{Xie} gives a sublevel
estimate on real balls using logarithmic Hausdorff content. We give
a direct slicing proof for the dimension range needed here.

\begin{lemma}\label{l:poly}
Let $E\subset\R^2$ be bounded with $\hd E>1$ and $L\subset\C^2$
compact. For some $C\ge1$ and every polynomial $P$ of total degree
at most $n$, $n\ge1$,
\[
                       \sup_L |P|\le C^n\sup_E|P|.
\]
\end{lemma}
\begin{proof}
Pass to the compact closure $K$ without changing the supremum.
Choose $1<s<\hd K$ and $0<\alpha<s-1$. By Frostman's lemma
\cite{Mattila} there is a probability $\mu$ supported by $K$ with
$\mu(B(x,r))\le C r^s$. Dyadic summation gives finite $(1+\alpha)$-energy,
where $I_\beta(\nu)=\iint|x-y|^{-\beta}\dd\nu(x)\dd\nu(y)$.

For a unit vector $\theta$ and intercept $b$ use the measures
$\mu_{\theta,b,h}=(2h)^{-1}\mathbf 1_{\{|\theta\cdot x-b|<h\}}\mu$
for $0<h<1$. Integrate over normalized directions and Lebesgue measure
on a fixed interval containing all relevant intercepts. The integral
of their masses is one. The integral of their $\alpha$-energies
is uniformly bounded by $C I_{1+\alpha}(\mu)$, since the common interval
of intercepts has length at most $2h$ and the fraction of directions
with $|\theta\cdot(x-y)|<2h$ is at most
$C\min(1,h/|x-y|)$. The integral of squared masses is therefore bounded
as well by boundedness of $K$.

Discard masses below a sufficiently small constant, then energies above
a sufficiently large constant. Markov and Cauchy--Schwarz leave a set
of parameter pairs of uniformly positive measure with mass bounded below
and energy bounded above. The limsup along $h=1/j$ still has positive
measure, by finiteness of the parameter measure. Fubini gives a fixed
direction and a positive-measure set $B$ of intercepts. At each such
intercept, normalized weak subsequential limits are probabilities on
the corresponding line section of $K$, with uniformly bounded
$\alpha$-energy by lower semicontinuity.

Choose orthogonal coordinates $(a,b)$ along and across these lines.
For each section probability restrict to points where its
$\alpha$-potential is at most twice the uniform energy bound and
renormalize. At least half the mass remains. The new measure $\nu$
has mass at most $Cr^\alpha$ in any complex disc of radius $r$, by
centring at a retained point and doubling the radius. Thus
$\int\log^-|a-z|\dd\nu(a)$ is uniformly bounded in $z\in\C$ by
integration of the disc bound. On any bounded target set of complex
$a'$ this gives
\[
       \log|a'-z|\le C+\int\log|a-z|\dd\nu(a)
\]
uniformly for bounded $z$, and the same holds for large $z$ by comparing
distances directly. Factor the polynomial in $a$ and sum the inequalities
for its roots, treating identically zero restrictions separately.
This gives a bound $C_1^n\sup_K|P|$ for bounded complex $a'$ and
$b\in B$. Repeat in $b$ with normalized Lebesgue measure on $B$,
which has a uniform linear disc bound. This proves the assertion.
\end{proof}

\begin{lemma}\label{l:growth}
Let $b_j$ be entire functions on $\C^2$ with
$\sup_L |b_j|\le C_L A^j$ on every compact $L$, where $A$ is
independent of $L$. If $|b_j(z)|\le C(z) B^j$ on $E$ as in
Lemma~\ref{l:poly}, $B>0$, then
$\limsup_j(\sup_L|b_j|)^{1/j}\le B$ on each compact $L$.
The conclusion holds uniformly for finite arrays at level $j$ if
the assumed bounds hold uniformly over each array.
\end{lemma}
\begin{proof}
Group $E$ by integer upper bounds on $C(z)$. One group still has
dimension greater than one by countable stability, so take the constant
uniform there. On a polydisc containing that group and $L$, truncate
the Taylor series at degree $\lfloor\epsilon j\rfloor$. For radii
$R_0<R_1$ the tail on the inner polydisc is bounded by
\[
 C_{R_1}A^j\sum_{n>\lfloor\epsilon j\rfloor}(n+1)(R_0/R_1)^n .
\]
Choose $R_1$ so large that its upper $j$th-root limit is less than $B$.
The polynomial estimate increases the upper limit to at most
$C^\epsilon B$, with $C$ independent of $R_1,\epsilon$. Let
$\epsilon\downarrow0$. This proof also applies to arrays. In particular
any entire function vanishing on the group is zero, by using the same
function for every $j$ and allowing arbitrarily small $B$.
\end{proof}

\begin{lemma}\label{l:domain}
Let $X$ be a connected real open set containing the far region. If
for $d$ in a subset of $\Sph$ of dimension greater than one the far
germ of $U_O(\cdot,d)$ extends as a single-valued Helmholtz solution
to $X$, a continued family exists on $X$.
\end{lemma}
\begin{proof}
Choose an orthonormal frame and use the entire parametrization
\[
 d(z)=(\sin z_1\cos z_2,\sin z_1\sin z_2,\cos z_1).
\]
Away from the two real poles, countably many bounded real boxes suffice.
Some box contains a preimage set $E$ of dimension greater than one
because the parametrization is Lipschitz on each compact box.
Start with the known family on a ball in the far region. At a point
already reached, expand in the three spatial coordinates. Its Taylor
coefficients of total order $j$ are entire functions of $z$ and satisfy
a common $C_L A^j$ bound as in Lemma~\ref{l:growth} by the local
Helmholtz estimate in Lemma~\ref{l:finite}. For parameters in $E$ the
coefficients are those of the given real-domain solutions by uniqueness.
If a real ball of radius $r$ about the point is relatively compact in
$X$, the same estimate on that ball gives the better pointwise
bound $C(z)(c r)^{-j}$, where $c>0$ is fixed after passing to a
smaller complex polydisc.

There are $\binom{j+2}{2}$ multiindices of order $j$.
The array estimate of Lemma~\ref{l:growth} therefore gives normal
convergence on every smaller polydisc, locally uniformly in the parameter. The field continues as
a solution there. On overlaps the continuations agree for $E$ by
single-valuedness, hence agree for all $z$ by the last assertion
of Lemma~\ref{l:growth}. Along a compact path take $r$ less than
its distance to the complement of $X$. The same $r$ is available
at every new centre, so a finite number of steps suffices.

Repeat for the three choices of polar axis. At any $d\in\cQ$ at
least one coordinate differs from both $1$ and $-1$. Taking it as
$d_3$, solve $\cos z_1=d_3$ with $\sin z_1\ne0$ and
$e^{\ii z_2}=(d_1+\ii d_2)/\sin z_1$. The quotient is nonzero
by $d_1^2+d_2^2=1-d_3^2$. Local holomorphic inverses exist.
Different choices agree for the same $d$ in the far region and
therefore throughout $X$ by spatial unique continuation. This
gives the claimed family.
\end{proof}

\section{Competitors selected after the direction}
\begin{proof}[Proof of Theorem~\ref{t:main}]
Write $G$ for the unbounded component of $X_D\cap X_O$.
Equality of far fields implies $U_D=U_O$ on $G$ by Rellich's lemma
and unique continuation. No equality on hidden components is used.

\paragraph{Competitors extending outside $O$.}
If $D\not\subset O$, then $D\cap X_O$ is nonempty since smooth
domains are interiors of their closures. In $X_O$ join a far point
to a point of this intersection by a path. At the first meeting
with $\overline D$ there is a small smooth boundary patch of $D$
in $X_O$ whose exterior side is connected locally and meets $G$.
Thus $U_O$ vanishes on the patch. Apply Proposition~\ref{p:graphs}
on $X_O$. Outside its exceptional set the patch would consist of
common zeros for all directions, excluded by the Green function
argument. This disposes of all such $D$ simultaneously.

\paragraph{Graphs for contained competitors.}
It remains to consider $I\subsetneq O$, possibly touching $\partial O$.
Cover the candidates by countably many normal graph charts, each with
a compact smooth reference boundary $M$ and tubular radius $a>0$.
In a chart every boundary is a graph $f_I$ with $|f_I|<a/4$,
the material is below the graph and the exterior above. The sets
outside the tube are fixed. To justify countability, embed all
candidates in a large box and choose for each a smooth defining
function equal to signed distance near the wall, negative inside,
and a fixed positive constant near the boundary of the box. Each
such function has a $C^1$ neighbourhood in which zeros have the
claimed description by strict normal monotonicity and the sign away
from the wall. Separability of $C^1$ on the box gives a countable
subcover of the chosen functions.

Fix one chart. Use countably many smooth graphs $g$ dense in the
uniform topology among continuous graphs with $|g|<a/2$, and write
$J_g$ for the corresponding domain. Define
\[
 E_g=\{d:\ \text{some matching }I\text{ in the chart has }
                              f_I<g\text{ everywhere}\}.
\]
Discard $\bigcup_{\hd E_g\le1}E_g$. For every remaining index
with $\hd E_g>1$ the exterior $X_{J_g}$ has a continued family
by Lemma~\ref{l:domain}. Indeed each witnessing field $U_I$ is
defined there and agrees with the far germ. The intersection of two
of these exteriors is the exterior of the higher of the two graphs,
which is connected. In tube coordinates, a continuous piecewise
linear reparametrization of the normal intervals takes the reference
graph to their maximum and fixes the tube endpoints. Hence the families
glue by their far germs to a family on
\[
                 X=\bigcup_{\hd E_g>1} X_{J_g}.
\]
If there is no remaining match in the chart, nothing is required.
For a retained match $(I,d_I)$ choose $\epsilon_n\downarrow0$ small
enough that the dense list contains graphs $g_n$ with
$\|g_n-(f_I+2\epsilon_n)\|_\infty<\epsilon_n$. Then $d_I\in E_{g_n}$
for every $n$. Since $d_I$ survived the discard, $\hd E_{g_n}>1$.
Every point of $X_I$ belongs to $X_{J_{g_n}}$ for all sufficiently
large $n$, so $X_I\subset X$. By connectedness,
$\cV(\cdot,d_I)=U_I(\cdot,d_I)$ on $X_I$.
Each point in $\partial I\cap X$ is therefore a zero on a local
boundary patch for that direction. After discarding the exceptional
set of Proposition~\ref{p:graphs} for this one $X$, every such point
is a zero for every direction. We make no claim on $\partial X$.

\paragraph{Separation in volume.}
Let $(I,d_I)$ and $(J,d_J)$ be retained matches in this chart.
Suppose $W=X_I\cap J$ is nonempty. The field $U_I(\cdot,d_I)$
has zero trace on $\partial W\cap\partial I$. Any other boundary
point $x$ lies in $\partial J\cap X_I\subset\partial J\cap X$.
There $\cV(x,d_J)=0$ by continuity from $X_J$ and the boundary
condition for $U_J(\cdot,d_J)$. The conclusion above for the
retained direction $d_J$ gives $\cV(x,d)=0$ for every real $d$.
In particular $U_I(x,d_I)=\cV(x,d_I)=0$. This argument requires
no far-field equality for $J$ at $d_I$. The field is nontrivial
in $W$ by connectedness of $X_I$ and continuation from the incident
wave at infinity. For a nonzero real component $v$ its restriction
lies in $H^1_0(W)$ even for irregular contacts. Indeed
$\operatorname{sgn}(v)(|v|-\epsilon)_+$ has compact support in $W$
by continuity up to the boundary and converges in $H^1$ by the
chain rule and vanishing of the weak gradient a.e. on the zero
level. Mollify inside $W$ for the final approximation.

Testing the equation with $v$ and using Sobolev on its zero extension
gives, for the whole-space Sobolev constant $C_S$,
\[
  0<\|v\|_2 \le |W|^{1/3}\|v\|_6
       \le |W|^{1/3} C_S\|\nabla v\|_2
       = |W|^{1/3} C_S k \|v\|_2 .
\]
Thus $|W|\ge (C_S k)^{-3}$. For distinct regular open sets at least
one of the two ordered open differences is nonempty. The indicators
of all retained competitors in the chart are uniformly separated in
the separable space $L^1(O)$ and hence form a countable set.

\paragraph{One contained competitor.}
Fix $I\subsetneq O$ and use the nonempty open set $W_0=X_I\cap O$.
Here $G=X_O$ and $U_I$ vanishes on $\partial O\cap X_I$ whenever
there is a match. The same truncation argument places the restriction
in the full complex Dirichlet eigenspace at $k^2$ on $W_0$. This space
is finite dimensional by zero extension and compact embedding on a
bounding ball. The restrictions for any finite list of distinct matching
directions are linearly independent. A linear relation would continue
to $X_I$, making a finite sum of the incident plane waves outgoing.
An entire outgoing Helmholtz solution is zero, and restriction to a
line with pairwise distinct directional projections gives independence
by the Vandermonde determinant. This proves finiteness for each $I$.

There are only countably many charts. All discarded sets have dimension
at most one, and the retained matches contribute at most countably
many directions. Countable stability of Hausdorff dimension finishes
the proof.
\end{proof}

\paragraph{Scope of verification and use of AI.}
OpenAI Codex assisted substantially with mathematical development,
proof revision, manuscript preparation and verification code.
The module \texttt{MovingDivisor} in \companion{} checks scalar
identities and inequalities used in the sector, area and separation
arguments. The accompanying Arb script tests explicit isolated
coincidences. The divisor, analytic continuation, scattering and
dimension arguments remain mathematical proofs outside Lean.

\end{document}